\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=23mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,enumitem}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{titlesec}
\definecolor{ink}{HTML}{154F5D}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Wentao Meng (contributor)}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.7em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2ex}{1ex}
\titlespacing*{\subsection}{0pt}{1.4ex}{.75ex}
\setlist{itemsep=.25em,topsep=.25em,leftmargin=1.6em}
\newtheorem{theorem}{Theorem}

\newcommand{\Pp}{\mathbb P}

\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\tail}{\overline\Phi}
\newcommand{\ph}{\varphi}

\numberwithin{equation}{section}
\author{Wentao Meng \\ {\small Contributor \quad \href{https://orcid.org/0009-0009-7776-1266}{ORCID 0009-0009-7776-1266}}}
\date{15 December 2026}
\usepackage{listings}
\title{\vspace{-19mm}\bfseries\color{ink}The Simes inequality for three two-sided Gaussian tests at every level}
\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
We give a computer-assisted proof that the Simes rejection probability for three two-sided Gaussian null tests is at most the nominal level, for every level strictly between zero and one and every positive semidefinite correlation matrix. Equality holds precisely when the absolute pairwise correlations all belong to $\{0,1\}$. We separate the nearly independent, nearly duplicate and small-level regions analytically. On a compact remainder we bound conditional threshold differences and Gaussian rectangle probabilities by interval arithmetic. The finite checker is printed in full, with ancillary scripts for reproducing the calculation.
\end{abstract}

\section{Statement and partition}
Let $X=(X_1,X_2,X_3)$ be centered Gaussian with unit variances and correlation matrix $R$. Write $\ph$ and $\tail$ for the standard normal density and survival function. For $P_i=2\tail(|X_i|)$, let
\[
 F_R(q)=\Pp\{\exists k\in\{1,2,3\}:P_{(k)}\le kq/3\}
\]
be the Simes rejection probability \cite{simes}.
\begin{theorem}\label{theorem}
For every positive semidefinite correlation matrix $R$ of order three and $0<q<1$, $F_R(q)\le q$. Equality holds if and only if every off-diagonal entry has absolute value zero or one.
\end{theorem}

Zhang \cite{zhang} proves the two-sided inequality at sufficiently small levels in every fixed dimension and, in dimension three, at $5\%$ and in an explicit neighborhood of that level. Wei \cite{wei} studies dimension-free control and local results, including a neighborhood of independence in his supplement. Our result addresses the whole level interval for three tests. The question for general dimension remains separate.

Put
\[
 z=\tail^{-1}(q/2),\qquad B=\tail^{-1}(q/3),\qquad A=\tail^{-1}(q/6).
\]
We have $0<z<B<A$. Nonrejection requires all three magnitudes below $A$, at least two below $B$, and at least one below $z$. By sign changes and permutation take $R_{12}=a,R_{13}=b,R_{23}=c$ with $0\le|c|\le b\le a\le1$. Write $s=\sqrt{(1-a)/2}$. The following overlapping regions cover the parameter space.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Range & Small correlations & Near duplicates & Remaining check\\
\midrule
$0<z\le1.6$ & $a\le0.07$ & $s\le0.015$ & $0.07\le a\le0.99955$\\
$1.6\le z\le4.5$ & $a\le0.12$ & $sz\le0.035$ & $0.12\le a\le0.99989$\\
$z\ge4.5$ & $a\le0.12$ & $sz\le0.035$ & Section~\ref{high}\\
\bottomrule
\end{tabular}
\end{center}

\section{A decomposition at two thresholds}\label{id}
First assume $R$ is positive definite. Let $R_i$ be the Benjamini--Hochberg \cite{bh} rejection count at level $q$ after setting $P_i$ to zero. Define
\begin{align*}
 H(x)&=\min(1,\tail(x)/\tail(A))-\min(1,\tail(x)/\tail(B)),\\
 G(x)&=\min(1,\tail(x)/\tail(B))-\min(1,\tail(x)/\tail(z)),\qquad W=H+G.
\end{align*}
$H$ vanishes below $B$, and $G$ below $z$. Let $u_i(x),v_i(x)$ be the conditional probabilities of $R_i\ge2$ and $R_i=3$, respectively, given $|X_i|=x$. Then
\begin{equation}\label{loo}
 \frac{q-F_R(q)}{q/3}=\sum_{i=1}^3\int_0^\infty[H(x)u_i'(x)+G(x)v_i'(x)]\dd x .
\end{equation}
Indeed $i$ is rejected precisely when $P_i\le qR_i/3$, in which case $R_i$ equals the actual count. Dividing the rejection indicator equally among rejected coordinates yields
$F_R(q)/(q/3)=\sum_i\sum_{k=1}^3\Pp(R_i=k\mid P_i\le kq/3)$.
Summation by parts over $k$ and integration against the differences $H,G$ of successive conditional survival functions give \eqref{loo}.

\subsection{Directed contributions}
Fix distinct $i,j$ with $k$ the remaining coordinate. Change the sign of $X_j$ if necessary to obtain the following correlations and conditional coefficients:
\begin{gather*}
 r=\rho_{ij}\ge0,\quad b'=\rho_{ik},\quad c'=\rho_{jk},\quad \sigma=\sqrt{1-r^2},\\
 \beta=\frac{b'-rc'}{\sigma^2},\qquad \gamma=\frac{c'-rb'}{\sigma^2},\qquad
 d^2=1-c'^2-\sigma^2\beta^2=1-b'^2-\sigma^2\gamma^2 .
\end{gather*}
Write $F_h(m)=\Pp(|N(m,d^2)|<h)$, $m_\pm=\beta x\pm\gamma y$,
$p_\pm=\ph((y\mp rx)/\sigma)$, $D_y=p_+-p_-\ge0$, $F_h^\pm=F_h(m_\pm)$ and $\delta_h=F_h^+-F_h^-$. At thresholds $y=B,z$ respectively define
\begin{align}
 L_B(x)&=H(x)[D_B F_z^++p_-\delta_z],\label{Lb}\\
 L_z(x)&=D_z\{G(x)(1-F_z^+)+H(x)(F_B^+-F_z^+)\}
     +p_-\{H(x)\delta_B-W(x)\delta_z\}.\label{Lz}
\end{align}
The right side of \eqref{loo} is the sum over the six ordered pairs of
\begin{equation}\label{pair}
 \frac r\sigma\left[\int_B^\infty L_B(x)\dd x+\int_z^\infty L_z(x)\dd x\right].
\end{equation}

To see this, condition by symmetry on $X_i=x$. The two remaining coordinates are fixed Gaussian residuals translated by a linear function of $x$. Differentiate their joint probability by translating one coordinate at a time. For $R_i\ge2$, either at least one other magnitude reaches $B$ or both reach $z$. Thus at $|X_j|=B$ the boundary contributes only if $|X_k|<z$, and at $|X_j|=z$ only if $z\le|X_k|<B$. For $R_i=3$ the boundary $z$ requires $|X_k|\ge z$. The boundary densities for the two signs are $p_\pm/\sigma$ and the conditional means are $m_\pm$. The speed of translation is $r$, giving the formulas. Positive definiteness ensures differentiability.

\subsection{Signs and uniform estimates}
$F_h$ is even and nonincreasing in $|m|$. Thus $\delta_h$ has sign opposite to $\beta\gamma$, allowing zero. Since $|m_+^2-m_-^2|=4|\beta\gamma|xy$,
\begin{equation}\label{deltabound}
 |\delta_h|\le \min\left\{1,\frac{|\beta\gamma|xy}{d^2}\min(1,1.65h/d)\right\}.
\end{equation}
Indeed $\sup|\ph'|<1/4$ gives $|F_h'(m)|\le |m|/(2d^2)$. Integrating the second derivative of the normal density over an interval of length $2h$ also gives $|F_h''|\le2h\ph(0)/d^3$. Use $F_h'(0)=0$ and integrate each bound between the absolute means.

If $c\ge ab$, then $a-bc,b-ac,c-ab$ are nonnegative. Thus $\theta_{lm}=-(R^{-1})_{lm}\ge0$ for distinct indices. In the conditional density given $X_i=x$, sum over both signs at $|X_k|=h$. The respective densities at $X_j=\pm y$ are proportional, with a common factor, to
\[
 \exp(\pm\theta_{ij}xy)\cosh((\theta_{ik}x\pm\theta_{jk}y)h).
\]
The positive side dominates, so each boundary has nonnegative net contribution. When $a>0$, $a-bc>0$ supplies a strict contribution at $B$. Below we need only consider $c<ab$.

\section{Small correlations}\label{small}
Put $\lambda(x)=\ph(x)/\tail(x)$. The normal tail inequalities $x<\lambda(x)<x+1/x$ for $x>0$ show both $\lambda(x)$ and $x/\lambda(x)$ increase. Let $H_j=\int_0^\infty x^j H(x)\dd x$ with $G_j$ analogous. Conditional normal moments give
\begin{align*}
 H_0&=\lambda(A)-\lambda(B),&G_0&=\lambda(B)-\lambda(z),\\
 2H_1&=A\lambda(A)-B\lambda(B),&2G_1&=B\lambda(B)-z\lambda(z).
\end{align*}
The zeroth moments decrease with $z$. Indeed, couple the two conditional tails by the same uniform quantile. In coordinates $-\log\tail(x)$ the matched values differ by a fixed distance, and their original height difference integrates $1/\lambda(x)$ along that interval. For first moments the half-difference of squared heights integrates $x/\lambda(x)$, hence these moments increase. In particular
\begin{equation}\label{moments}
 H_1\le\log2,\quad G_1\le\log(3/2),\quad
 H_0\le(\log2)/B,\quad G_0\le\log(3/2)/z.
\end{equation}

All terms involving $D_y$ in \eqref{Lb}--\eqref{Lz} are nonnegative. For $\beta\gamma\le0$, only $-p_-W\delta_z$ can be negative. For $\beta\gamma\ge0$ the adverse terms are $p_-H\delta_z$ at $B$ and $p_-H\delta_B$ at $z$. By \eqref{deltabound} and $p_-\le\ph(y)$ the adverse contribution per ordered pair is bounded by
\begin{equation}\label{neg}
 \frac{r|\beta\gamma|}{\sigma d^2}\max\left\{
 z\ph(z)\log3,\ [B\ph(B)\min(1,1.65z/d)+z\ph(z)]\log2\right\}.
\end{equation}
Over the six pairs, $\sum r|\beta\gamma|\le a(1-a)^{-2}\sum r^2$, since
$|\beta\gamma|\le(\beta^2+\gamma^2)/2\le(b'^2+c'^2)/(2(1-a)^2)$.
Also $\sigma\ge\sqrt{1-a^2}$ and $d^2\ge1-2a^2/(1-a)$ by the smallest eigenvalue bound on a two-coordinate correlation matrix.

\subsection{The region \texorpdfstring{$0<z\le1.6,\ a\le0.07$}{z up to 1.6}}
Here $0.43<B<1.86$ and $d>0.99$. For $y\le x\le4$ and $y=B,z$,
\begin{equation}\label{Dlow}
 D_y=2\ph(y)\exp\left(-\frac{r^2(x^2+y^2)}{2\sigma^2}\right)
 \sinh(rxy/\sigma^2)\ge1.9\,rxy\ph(y).
\end{equation}
The limiting $H_1,G_1$ at $z=0$ exceed $0.489,0.234$ respectively. Using $x\tail(x)\le\ph(x)$, the tails above four cost less than $0.002$ each. Thus $\int_B^4 xH(x)\dd x>0.48$ and $\int_z^4xG(x)\dd x>0.22$.

In \eqref{neg} we have
\[
 \frac{B\ph(B)}{z\ph(z)}\min(1,1.65z/d)<1.23.
\]
For $z\le0.6$ use $B\ph(B)\le\ph(1)$. For $0.6\le z\le1$ use $z\ph(z)\ge0.6\ph(0.6)$. Above one, $x\ph(x)$ decreases. Thus the total adverse contribution is at most $0.14z\ph(z)\sum r^2$.

For $z\le0.6$, $1-F_z^+\ge2\tail(z/d)>0.54$. The term $G D_z(1-F_z^+)$ on $[z,4]$ alone contributes at least $1.9\cdot0.54\cdot0.22\,z\ph(z)\sum r^2$. For $z\ge0.6$ and $B\le x\le4$, $|m_+|\le0.07(4+1.86)/0.93<0.442$, so $F_z^+>0.40$. Moreover $B\ph(B)/(z\ph(z))\ge2/3$ by increasing $\lambda$. Hence $H D_B F_z^+$ contributes at least $1.9\cdot0.40\cdot0.48\cdot(2/3)z\ph(z)\sum r^2$. Both bounds dominate the adverse terms away from independence.

\subsection{The region \texorpdfstring{$z\ge1.6,\ a\le0.12$}{z from 1.6 upwards}}
By $z\ph(z)\le(3/2)B\ph(B)$ and \eqref{neg} the total adverse contribution is at most $0.29 B\ph(B)\sum r^2$. For $B\le x\le B+2/B$ we have $|\beta x+\gamma B|\le (0.12/0.88)(2B+2/B)$. Since $(B-z)z\le\log(3/2)<0.406$, it follows that $z-|m_+|>0.90$ and $F_z^+>0.60$.
In the identity in \eqref{Dlow} put $v=rxB/\sigma^2$ and $\eta=r(x/B+B/x)/2\le0.17$. Then
\[
 \ee^{-\eta v}\sinh v
 =\frac v2\int_{-1}^1\exp((t-\eta)v)\dd t\ge(1-\eta)v
\]
by retaining the interval $[2\eta-1,1]$ symmetric around $\eta$. Thus $D_B\ge1.66\,r xB\ph(B)$. In the $-\log\tail(x)$ coordinate the integral of $H$ is $\log2$, and the cost of truncation is at most $\ee^{-2}$ since $\tail(B+2/B)/\tail(B)\le\ee^{-2}$. Consequently
\[
 \int_B^{B+2/B} xH(x)\dd x\ge\frac{B^2}{B^2+1}(\log2-\ee^{-2})>0.39 .
\]
The positive contribution is at least $1.66\cdot0.60\cdot0.39\,B\ph(B)\sum r^2$, proving strictness away from independence.

\section{Near duplicates}\label{dup}
Write $U=|X_1|$, $V=|X_2|$, $W_0=|X_3|$. Replacing both of the first two coordinates by $X_1$ gives the nonrejection event
\[
 N_1=\{U<B,\ W_0<A,\ \min(U,W_0)<z\}.
\]
Define $N_2$ analogously and let $N$ denote original nonrejection. For a duplicate with absolute correlation $r<1$ with the outsider, put $f_z(x)=\Pp(|N(rx,1-r^2)|\ge z)$. Then
\begin{equation}\label{dupgap}
 \Pp(N_1)-(1-q)=\frac q3\int_z^\infty (W(x)+2G(x))f_z'(x)\dd x\ge0.
\end{equation}
Indeed the left side equals
$\Pp(U\ge B,W_0\ge z)+\Pp(W_0\ge A,U\ge z)-\Pp(U\ge z,W_0\ge z)$.
Condition on the first magnitude in each term and integrate by parts. The folded normal tail increases with the absolute mean, strictly for $0<r<1$ and $x>0$. At $r=1$ rejection has probability $q$.

The loss $N_1\setminus N$ has two parts. First, $U<B,V\ge A$ with $\min(U,W_0)<z$ and $W_0<A$. Second, if $V<A$, all three magnitudes are below $A$ and one is below $z$, leaving precisely
\[
 U<z,\qquad B\le V<A,\qquad B\le W_0<A.
\]
Both losses are charged. Two disjoint subsets of the gain $N\setminus N_1$ are
\begin{align*}
 &B<U<A,\quad V<B,\quad W_0<z,\\
 &z<U<B,\quad V<z,\quad z\le W_0<A .
\end{align*}
Interchange $U,V$ for $N_2$ and average the two comparisons.

Let $s>0,\ d_0=\sqrt{1-s^2}$. In terms of independent standard normals $T,D,E$, write
\[
 X_1=d_0T+sD,\quad X_2=d_0T-sD,\quad X_3=\alpha T+\beta_0D+\nu E,
 \qquad \alpha=\frac{b+c}{2d_0},\quad \beta_0=\frac{b-c}{2s}.
\]
These three coefficients of $X_3$ are nonnegative with squared sum one. Put $\kappa=\alpha/d_0\in[0,1]$ since $b\le a$, and $P=\sqrt{\beta_0^2+\nu^2}$. Then
\begin{equation}\label{kappa}
 1-\kappa=\frac{P^2-s^2}{d_0^2(1+\kappa)},\qquad
 P^2\le s^2+2(1-\kappa).
\end{equation}
We describe gain strips only for $T>0$, comparing to $N_1$ for $D=u>0$ and to $N_2$ for $D=-u<0$. Reflection in all three variables cancels the factor $1/2$ from averaging.

\subsection{The region \texorpdfstring{$z\ge1.6,\ sz\le0.035$}{z from 1.6 upwards}}
Normal tail bounds give
\begin{equation}\label{gaps}
 0.30<(B-z)z<0.406,\qquad (A-B)z>0.38,\qquad
 0.60<(A-z)z<1.10 .
\end{equation}
For example $\log3=\int_z^A\lambda(x)\dd x$ implies $A-z\le(\log3)/z$. Then $\lambda(x)\le A+1/z$ on $[z,A]$ gives the two lower bounds involving $A$. Moreover $B'=\lambda(z)/\lambda(B)>z/B$, so $(B-z)z$ is increasing and $B>1.79$ at $z=1.6$. Conditioning on either tail of $X_2$ bounds the two losses together by
\begin{align}
 &\frac q3\tail\left(\frac{aA-B}{2sd_0}\right)
 +\frac{2q}3\tail\left(\frac{aB-z}{2sd_0}\right)\notag\\
 &\qquad\le\frac q3\tail(0.188/(sz))+\frac{2q}3\tail(0.148/(sz)).\label{duploss}
\end{align}

Take $0.8\le u\le1.2,\ 0<v<su/2$. Use the two gains respectively at $D=-u,d_0T=B+v$ and $D=u,d_0T=z+v$. The higher and lower coordinates are the threshold plus $v\pm su$ and qualify by \eqref{gaps}. The conditional means of the outsider are
\[
 m_-=\kappa(B+v)-\beta_0u,\qquad m_+=\kappa(z+v)+\beta_0u.
\]
If $m_-\le z$, then $m_-\ge-1.2$, so the conditional probability of $W_0<z$ on the first strip is at least $0.49$. Deterministic equality at an endpoint has zero strip area. If $m_->z$, then
\[
 (1-\kappa)z^2+\beta_0uz<0.427,\qquad \kappa>0.83,\qquad Pz<0.93.
\]
By \eqref{kappa}, $(1-\kappa)z\le0.52(\beta_0+\nu)$. Hence
$z-0.52\nu\le m_+\le z+0.448/z$. Also $A-m_+>0.15/z$ and $\nu z<0.93$. For $\nu>0$, take a length $0.15$ interval for $E$ starting at $\max(0,(z-m_+)/\nu)$. It yields $z\le X_3<A$ with probability at least $0.03$. At $\nu=0$ use the deterministic bound.

Both $T$ densities are at least $0.95\ph(B)$ since $((B+v)^2/d_0^2-B^2)/2<0.04$. Integrating the better strip pointwise gives an average gain at least
\[
 0.4\cdot0.19\cdot0.4s\cdot0.95\ph(B)\cdot0.03>0.00028\,qsz.
\]
This exceeds \eqref{duploss}. Indeed replace $\tail(x)$ by $\ph(x)/x$. Dividing by $qh$, $h=sz$, gives increasing upper bounds with sum below $0.00024$ at $h=0.035$.

\subsection{The region \texorpdfstring{$0<z\le1.6,\ 0<s\le0.015$}{z up to 1.6}}
Here $B-z>0.18,\ A-B>0.25,\ A-z>0.47$ by decreasing quantile gaps and evaluation at $1.6$. For $z\le0.5$ also $A-z>0.75$. Since $|U-V|\le2s|D|$, the first loss requires $|D|>0.125/s$ and $\min(U,W_0)<z$. Conditional on either $X_1$ or $X_3$ in the central interval, $D$ has mean of magnitude at most $z$ and variance at most one. For the second loss, conditional on $|X_1|<z$ at a fixed value of $X_1$, $X_2$ has mean of magnitude at most $z$ and standard deviation at most $2s$. Using $\Pp(|X_1|<z)\le z$, both averaged losses together are at most
\begin{equation}\label{losscentral}
 4z\tail(0.125/s-1.6)+2z\tail(0.09/s)<10^{-6}\min(z,s).
\end{equation}
Indeed use $\tail(x)\le\ph(x)/x$ and $z/\min(z,s)\le1.6/s$. The resulting bounds are largest at $s=0.015$.

For $0.5\le z\le1.6$ use the same strips with $0.65\le u\le0.75,\ 0<v<su/2$. For $|m_-|\le z$ the first conditional probability is at least $0.34$. If $m_-<-z$, then $z<m_+<2\beta_0 u-z\le1$ and $A>1.26$. If $m_->z$ then $(1-\kappa)z^2+\beta_0uz<0.416$. Since $B-z<0.51$ and $v<0.006$ we have $\kappa>0.49$ and $Pz<0.92$. Equation~\eqref{kappa} gives $(1-\kappa)z\le0.63(\beta_0+\nu)$, whence $z-0.63\nu\le m_+\le B+2v<A-0.23$. In both latter cases the second conditional probability is at least $0.04$, using an interval of length $0.20$ as above. The $T,D$ densities exceed $0.07,0.30$, so the gain exceeds $0.10\cdot0.30\cdot0.325s\cdot0.07\cdot0.04>2\cdot10^{-5}s$.

For $0<z<0.5$ use only the second strip, taking $0.52\le D=u\le0.60$, $d_0T=z+su-v$ and $0<v<\min(z,su/2)$. Here $V=z-v<z$ and $z<U<B$. The third conditional mean $m$ satisfies
\[
 z-m\le(1-\kappa)z-\beta_0u\le0.502\nu^2,\qquad
 m\le z+0.609\le A-0.14,
\]
using \eqref{kappa} and $\beta_0^2\le\beta_0$. A normal interval of length $0.14$ starting at $\max(0,(z-m)/\nu)$ when $\nu>0$ shows that $\Pp(z\le X_3<A\mid T,D)>0.04$, also immediate for $\nu=0$. The gain is at least $0.08\cdot0.33\cdot0.34\cdot0.26\min(z,s)\cdot0.04$. Both cases strictly beat \eqref{losscentral}.

\section{Remaining correlations at small nominal levels}\label{high}
Let $z\ge4.5,\ a\ge0.12,\ sz\ge0.035$. Put $\eta=r/(1-r)$. For $x\ge y\ge z$, $r/\sigma\le\eta$ and $p_-\le\ph(z)\exp(-\eta z^2)$. By the two sign cases and \eqref{moments}, the adverse contribution per pair is bounded by
\[
 \eta\ee^{-\eta z^2}\ph(z)\max\{H_0+G_0,2H_0\}
 \le\frac{2\log2}{\ee}\frac{\ph(z)}{z^3}.
\]
The total is below $3.1\ph(z)/z^3$.

\subsection{Moderate correlations}
For $0.12\le a\le0.75$ use only $H D_B F_z^+$ for both orientations of the strongest pair on $B\le x\le B+2/B$. Since $ax<B$, the coefficients of $b',c'$ in $m_+$ are nonnegative. Thus $|m_+|\le a(x+B)/(1+a)<z$ and $F_z^+>0.49$. Since $p_-/p_+=\exp(-2aBx/(1-a^2))$,
\[
 D_B\ge0.99\,\ph(B)\exp\{aB^2/(1+a)\}
 \ge0.99\cdot(2/3)\ph(z)\exp(0.107z^2).
\]
As in Section~\ref{small},
$\int_B^{B+2/B}H(x)\dd x\ge(\log2-\ee^{-2})/(B+3/B)>0.45/z$.
The two orientations contribute at least $0.034\exp(0.107z^2)\ph(z)/z$, strictly exceeding the total adverse bound.

\subsection{Strong correlations}
For $a\ge0.75$ use Section~\ref{dup} with $\sigma=\sqrt{1-a^2}=2sd_0$. For $0.8\le v\le1.2$ use the positive boundaries $X_2=B+\sigma v,X_1=B$ and $X_1=z+\sigma v,X_2=z$. The conditional means are
\[
 m_-=\kappa(B+\sigma v/2)-\beta_0 d_0v,\qquad
 m_+=\kappa(z+\sigma v/2)+\beta_0 d_0v .
\]
If $m_-\le z$, then $m_-\ge-1.2$ yields $F_z^+\ge0.49$ on the first boundary. Otherwise $\kappa>0.90$. Let $D_0=z(1-\kappa)-\kappa\sigma v/2$. Then $D_0+\beta_0d_0v<B-z<0.406/z$. If $m_+<z-\nu$ then
\[
 D_0>\beta_0d_0v+\nu\ge0.74P,\qquad
 D_0\le zP^2/(d_0^2(1+\kappa))<zP^2/1.65 .
\]
This implies $D_0>0.74^2\cdot1.65/z$, a contradiction. Thus $1-F_z^+\ge\tail(1)>0.15$ on the second boundary in this case. At least one of the two probability factors is always at least $0.14$.

At $y=B$ or $z$, for $x=y+\sigma v$,
\[
 D_y\ge0.99\ph\left(y\sqrt{(1-a)/(1+a)}-av\right)\ge0.35\exp(-z^2/14),
\]
since the absolute argument is at most $\max\{(z+0.406/z)/\sqrt7,1.2\}$. Write $R_y=\tail(y+\sigma v)/\tail(y)$. Using $z\sigma v=2d_0v sz>0.052$, $\sigma v<0.8$ and the two hazard bounds gives
\[
 1-R_y\ge1-\ee^{-0.052},\qquad
 R_y\ge\exp[-\sigma v(y+\sigma v/2+1/y)]\ge\exp(-0.8z-0.6).
\]
The respective weights $H(B+\sigma v)=\min(1-R_B,R_B)$ and $G(z+\sigma v)=\min(1-R_z,R_z/2)$ are at least $0.04\exp(-0.8z-0.6)$. With $\dd x=\sigma\dd v$ in \eqref{pair}, the positive contributions total at least
\[
 0.75\cdot0.4\cdot0.14\cdot0.35\cdot0.04
 \exp(-z^2/14-0.8z-0.6)>3.1\ph(z)/z^3.
\]
For the final comparison use $z=4.5$ and the increasing ratio of the two sides.

\section{Sufficient tests on the compact remainder}\label{compact}
A box is accepted if any of the following sufficient tests succeeds strictly. Otherwise it is split at an integer midpoint into closed children sharing that endpoint. Floating point is used only for the choice of cut, quadrature subdivision count and initial integer square root guesses.

\subsection{Conditional threshold differences}
In \eqref{pair} substitute $x=y+\sigma v$, $v\ge0$. With $k_0=(b'-rc')/\sigma$ and $j_0=(c'-rb')/\sigma$,
\begin{align*}
 m_+&=(b'+c')y/(1+r)+k_0v,& m_-&=(b'-c')y/(1-r)+k_0v,\\
 p_+&=\ph(y\sigma/(1+r)-rv),& p_-&=\ph(y(1+r)/\sigma+rv).
\end{align*}
Use $|k_0|,|j_0|\le1$ and both expressions $d^2=1-c'^2-k_0^2=1-b'^2-j_0^2$. The coefficients of $y$ in the two means have magnitudes bounded by $2$ and $\sqrt{2/(1-r)}$, respectively, using $|b'-c'|\le\sqrt{2(1-r)}$. The latter bound can be relaxed to 200 on the compact region.

The ratio $R_y=\tail(y+\sigma v)/\tail(y)$ decreases separately in $y$ and $\sigma v$. At $B$ we have $H=\min(1-R_B,R_B)$. At $z$ we have
\[
 H=[\min(1-3R_z/2,3R_z/2)]_+,\quad
 G=\min(1-R_z,R_z/2),\quad W=\min(1-R_z,2R_z).
\]
Use endpoints and breakpoints to enclose these functions. For $F_h(m)$ use monotonicity in $|m|$ and bound the two tails in $\tail((|m|-h)/d)-\tail((|m|+h)/d)$ separately. A second upper bound multiplies $2h$ by the maximum density on the interval. If a lower bound for $d$ is zero we use bounds valid for every positive $d$.

\paragraph{Short version.}
Keep only the positive contributions $H D_B F_z^+$ and $G D_z(1-F_z^+)$ for $0\le v\le2$ with ten equal cells. To bound all adverse terms let $M_y=\ph(y(1+r)/\sigma)\ge p_-$. For $\beta\gamma\le0$ their total is at most
\[
 \frac r\sigma M_z\min\{H_0+G_0,\ 1.1z|\beta\gamma|/d^2\}.
\]
For $\beta\gamma\ge0$ it is at most
\[
 \frac r\sigma\min\{(M_B+M_z)H_0,\
    0.7(BM_B+zM_z)|\beta\gamma|/d^2\}.
\]
These follow from \eqref{deltabound} and \eqref{moments}. Use the larger bound if the sign is unknown, taking upper bounds on $H_0,G_0$ at the smallest $z$.

\paragraph{Full version.}
Use $g$ subdivisions per unit on $0\le v\le7$ for all terms in \eqref{Lb} and \eqref{Lz}. For terms in $\delta_h$ use the sign, interval subtraction of two centered probabilities and \eqref{deltabound} with $\beta\gamma=k_0j_0/\sigma^2$. Beyond the truncation only negative terms need be charged. Since
\[
 R_y p_-\le\exp(-\sigma^2v^2/2)\ph(rv)=\ph(v)
\]
and the relevant weights are bounded by $R_B$, $2R_z$ or $1.5R_z$, subtracting $4r\tail(7)$ per ordered pair suffices. Grid refinement affects efficiency alone.

\subsection{Direct comparison with a duplicate}
When $a\ge0.8$ and $aA>B$ set $\sigma=\sqrt{1-a^2}$, $h=(aA-B)/\sigma$. The first loss in each comparison is bounded by the smaller of
\[
 2\tail(A)\tail(h),\qquad
 2\ph(A)(\sigma/a)[\ph(h)-h\tail(h)] .
\]
The latter replaces the density in $2\int_A^\infty\ph(t)\tail((at-B)/\sigma)\dd t$ by $\ph(A)$ and integrates. For the second loss use $2(1-q)\tail((B-az)/\sigma)$ by conditioning on $U<z$. When $aB>z$ take the minimum with the two analogous bounds replacing $(A,B)$ by $(B,z)$. For the duplicate slack in \eqref{dupgap}, integrate a lower bound after $x=z+\sqrt{1-r^2}\,v$ on $0\le v\le3$ with 24 cells. Try $N_1$ alone first, then average both comparisons and add gain strips from Section~\ref{dup}.

Subdivide $|D|=u\in[1/8,17/8]$ into 16 cells and $w\in[-1,1]$ into four. Take $d_0T=y+su w$ for $y=B,z$. The high and low coordinates are $y+su(w\pm1)$. Keep only entire cells satisfying the strip thresholds, ignoring zero-measure boundaries. The third coordinate has conditional mean $\alpha T\pm\beta_0u$ and variance $\nu^2$. At $B$ use $F_z$, at $z$ use $F_A-F_z$, now with standard deviation $\nu$. The signs correspond to the two duplicate comparisons, and reflection cancels averaging. The density factor is $\ph(T)\ph(u)su/d_0$, integrated over $u,w$ and lowered by replacing $1/d_0$ with one. The disjoint high-coordinate restrictions permit addition.

\subsection{Conditioning on a central coordinate}
Put $p_0=1-q$. Write $N_i^*$ for the event $|X_i|<z$ with both other magnitudes below $A$ and at least one below $B$. Their union is $N$. By inclusion-exclusion,
\begin{align}
 \frac{\Pp(N)}{p_0}
 &=\sum_i\Pp(N_i^*\mid |X_i|<z)
 -\sum_{i<j}\Pp(|X_j|<z,\ |X_k|<A\mid |X_i|<z)\notag\\
 &\quad+\Pp(|X_2|,|X_3|<z\mid |X_1|<z),\label{inc}
\end{align}
where $k$ is the remaining index. At a box endpoint $z=0$ we enclose only the right limit. In the second sum bound each term above by
\[
 (1-2\tail(z/\sqrt{1-\rho_{ij}^2}))(1-2\tail(A/d)),
\]
since the centered interval probability is maximized at mean zero and $d$ is the conditional standard deviation after two coordinates. The last term is at least $p_0^2$ by the \v{S}id\'ak rectangle inequality \cite{sidak}.

\paragraph{Centered comparison.}
Condition on $X_i=x$, using $0\le x\le z$ by symmetry. For each remaining coordinate written as $\rho x+\sqrt{1-\rho^2}\,U'$ replace the magnitude thresholds by
$A'=(A-|\rho|x)/\sqrt{1-\rho^2}$ and $B'=(B-|\rho|x)/\sqrt{1-\rho^2}$ on the centered residual $U'$. By the triangle inequality the new nonrejection event implies the desired one. Write $a_j,b_j$ for the two residual exceedance probabilities. Given both magnitudes reaching their $B'$ cutoffs, the probability that row $j$ reaches $A'_j$ is at least $a_j/b_j$ by monotonicity of the folded bivariate conditional tail. If $p$ is the joint probability of crossing both lower cutoffs, the rejection probability is bounded by
\[
 \sum_j a_j+p\left(1-\sum_j a_j/b_j\right)
 \le \sum_j\max(a_j,b_j/2),
\]
using $p\le b_j$. This final bound increases with $x$. Conditional on being below $z$, $|X_i|$ is stochastically smaller than the uniform law on $[0,z]$, so use right endpoints of equal intervals.

\paragraph{Translated rectangle comparison.}
Alternatively use equal-probability bins of the conditional $|X_i|$ law, with quantile $\tail^{-1}(1/2-u p_0/2)$ for $0\le u\le1$. Enclose the signed residual thresholds
\[
 A_j^\pm=(A\mp\rho_{ij}x)/\sqrt{1-\rho_{ij}^2},
 \qquad B_j^\pm=(B\mp\rho_{ij}x)/\sqrt{1-\rho_{ij}^2}
\]
from below, clipping at zero since the actual thresholds are positive. Lowering thresholds shrinks nonrejection. For residual correlation
$\eta=(\rho_{jk}-\rho_{ij}\rho_{ik})/\sqrt{(1-\rho_{ij}^2)(1-\rho_{ik}^2)}$,
let $J(h,k;\eta)$ denote the standard bivariate upper-tail probability. The reduced nonrejection probability is
\begin{align}
 1-\sum_{\sigma=\pm}\left[\tail(A_j^\sigma)+\tail(A_k^\sigma)\right]
 +\sum_{\sigma,\tau=\pm}\Big[
 &J(A_j^\sigma,B_k^\tau;\sigma\tau\eta)
 +J(B_j^\sigma,A_k^\tau;\sigma\tau\eta)\notag\\
 &-J(B_j^\sigma,B_k^\tau;\sigma\tau\eta)\Big].\label{biv}
\end{align}
The derivative of $J$ in its correlation is the joint density at the two cutoffs by differentiation of the Gaussian density and integration by parts. Thus choose the relevant endpoint separately for positive and negative terms and use continuity for degenerate endpoints. Take the larger of this and the centered lower estimate on each conditional bin. For the last term of \eqref{inc} one can likewise use four-quadrant inclusion-exclusion for the two cutoffs both equal to $z$.

\section{Directed arithmetic and coverage}
\subsection{One-dimensional normal functions}
The arithmetic unit is $2^{-30}$. The base table gives floors of $2^{30}\tail(x),2^{30}\ph(x)$ at $x=j2^{-14}$ for $0\le x\le9$. Starting at $\tail(0)=1/2$, enclose $\ph(0)$ by integer square roots and the alternating series in $\pi=16\arctan(1/5)-4\arctan(1/239)$. For step $h=2^{-14}$, use
\[
 \ph(x+hv)=\ph(x)\exp[-xhv-h^2v^2/2].
\]
Degree seven and eight Taylor polynomials bound the exponential from below and above for $v\in[0,1]$. Update the density at $v=1$ and integrate to update the survival function. Round outwards at denominator $10^{46}$ and verify coincidence of floors at every point. The same table was obtained separately by Arb ball arithmetic. Both have SHA-256 digest
\begin{center}
{\footnotesize\texttt{2ad34ddf6739c848ba89b2e52c19f1f6aa71ddfc665e65600f53e7cd46fa4f8c}}.
\end{center}
Linear interpolation has error bounded by the squared spacing times the supremum of the absolute second derivative divided by eight. Both derivative bounds are below one, so the error is below half a unit. Including table flooring and interpolation flooring, subtracting one and adding three units suffices. For arguments at least nine use zero and three units. Invert tails by monotone bisection.

\subsection{Bivariate tails}
Use Owen's function \cite{owen}
\[
 T(h,t)=\frac{1}{2\pi}\int_0^t\frac{\exp[-h^2(1+x^2)/2]}{1+x^2}\dd x.
\]
It is odd in $t$. For $h,k>0$, $|\eta|<1$ and $\sigma=\sqrt{1-\eta^2}$,
\[
 J(h,k;\eta)=\frac{\tail(h)+\tail(k)}2
 -T\left(h,\frac{k-\eta h}{\sigma h}\right)
 -T\left(k,\frac{h-\eta k}{\sigma k}\right).
\]
For a zero cutoff $J(0,k;\eta)=\tail(k)/2+T(k,\eta/\sigma)$. For $t>1$,
\[
 T(h,t)=\frac{\tail(h)+\tail(ht)}2-\tail(h)\tail(ht)-T(ht,1/t).
\]
These formulas follow by decomposing the Gaussian plane into angular sectors. At $\eta=1$ use $\tail(\max(h,k))$, at $\eta=-1$ use zero.

Use a grid on $0\le h\le8$, $0\le t\le1$ with spacings $1/256$ and $1/512$. The integrand is $f(x)=\ph(h)\ph(hx)/(1+x^2)$. On $[0,1]$ we have $|f''|\le2$ by differentiation and $h^2\exp(-h^2/2)\le2/\ee$. Also $|T_{hh}|\le1/(2\pi)$ and $|T_{tt}|\le1/2$. The first follows from $|(v^2-1)\exp(-v^2/2)|\le1$ under the integral. The total error of composite trapezoids and linear interpolation in both coordinates is at most
\[
 \frac{2}{12\cdot512^2}+\frac{1}{16\pi\cdot256^2}+\frac{1}{16\cdot512^2}.
\]
This is under 1,300 arithmetic units. Both $hx$ and $x^2$ are exact on the grid. Each density factor is at most one with error below four units. Two floors, trapezoidal averaging and bilinear interpolation cost less than another 32 units in total. The implementation allows 2,450 units on each side. For $h\ge8$ use $0\le T(h,t)\le\tail(h)/2$ when $t\ge0$.

\subsection{Finite coverage}
Intersect closed boxes of $a,b,|c|,z$ with $0\le|c|\le b\le a$ and consider both signs of $c$. Positive boxes satisfying $c\ge ab$ use Section~\ref{id}. Otherwise impose $c\ge ab-\sqrt{(1-a^2)(1-b^2)}$ and positive conditional variances. A box with no positive definite input may be discarded at this stage.
\begin{center}\small
\begin{tabular}{@{}lr@{}}
\toprule
Verification step & Count\\
\midrule
Root boxes, including both signs & 154\\
Internal bisections & 222\,146\\
Geometric pruning or analytic sign criterion & 2\,632\\
Short conditional difference & 5\,512\\
Full conditional difference, original and refined & $101\,946+9\,124$\\
Duplicate comparison & 10\,714\\
Centered comparison & 2\,717\\
Conditional rectangles & 89\,655\\
Unresolved leaves & 0\\
\bottomrule
\end{tabular}
\end{center}
The maximum depth was 44. The leaf count is $222\,300=222\,146+154$. Counts use final return codes, so some infeasible leaves may close inside the central or duplicate test. The checker verifies root endpoints and bisections. Products use signed 128-bit intermediates with arithmetic right shift for floor division. Integer square roots are corrected by exact adjacent squares. The build enables signed overflow traps. Timing and branch-selection heuristics play no part in acceptance.

\subsection{Singular inputs and equality}
Approximate a singular matrix by $R_\epsilon=(1-\epsilon)R+\epsilon I$. Marginal continuity gives zero probability to threshold faces, so $F_R(q)$ is continuous in $R$. If $0<a<1$ and $c\ge ab$ the matrix is positive definite since
\[
 (1-a^2)(1-b^2)-(c-ab)^2\ge(1-a)(1+a-2b^2)>0.
\]
For other singular points with $0<a<1$ use the strict analytic bounds, or approximate at fixed $q$ within the finite verification. In the latter case some accepting leaf recurs along a subsequence. Its strictly positive lower margin is fixed, multiplied by $1-q$ for central comparisons or by $q/3$ for threshold differences. A geometric exclusion cannot contain a positive definite approximant, and the analytic sign criterion cannot recur with $c<ab$. If approximants leave the compact region, the analytic estimates have positive lower margins near the fixed point by their explicit bounds. Thus strictness persists. At $a=1$ necessarily $b=c$. Equation~\eqref{dupgap} is strict for $0<b<1$, and equality holds for $b=0,1$. Independence gives equality by \eqref{loo}. This proves Theorem~\ref{theorem}. \hfill$\square$

\subsection{Reproduction}
The ancillary scripts require Python 3.10 or later and its standard library. The appendix prints the three C++20 source listings for a little-endian platform with GNU C++ and signed 128-bit integers. In a fresh copy of the extracted source tree, the following commands reproduce the check on a typical Linux host. The first script copies the three displayed listings from the TeX source and checks their digests without compiling or executing them. Compilation is a separate manual step.
\begin{small}
\begin{verbatim}
python3 -B anc/read_listings.py
python3 -B anc/normal_rational.py
python3 -B anc/tri_constants.py
python3 -B anc/tri_events.py
g++ -std=c++20 -O2 -ftrapv -D_GLIBCXX_ASSERTIONS tri_core.cpp -o tmp/tri
python3 -B anc/tri_run.py --exe tmp/tri --jobs 1 --grid 6
\end{verbatim}
\end{small}
The output \texttt{tmp/result.json} records all root boxes and counts. The base grid uses six subintervals per unit for the full integral, with adaptive coarsening and refinement. A second run with base grid eight and a different optimization level gave 149,810 internal nodes, 149,964 leaves and no unresolved boxes. Both checks share the argument and most code. The two auxiliary checks examine 44 groups of rational bounds and all $4^3$ threshold triples. They help verify the analytic constants, both loss types, the gains, the leave-one-out identity and inclusion-exclusion.
\section*{Contribution and use of AI}
Wentao Meng is the human contributor. OpenAI Codex was used extensively for mathematical reasoning, computational checks and manuscript preparation. The text is primarily AI-generated. Human checking and understanding cover parts of the work. No external peer review or formal verification is claimed.

\clearpage
\appendix
\section{Complete finite verification algorithm}
The source below is part of the proof. The first listing calls the two header files printed immediately afterwards. The cut selection, root tests, interval operations and terminal conditions can be inspected independently of the reported run.

\subsection{tri\_core.cpp}
\begin{lstlisting}
// Entire finite core for the high-level end of the 3D Simes proof.
// Every analytic bound uses fixed point integers, unit U = 2^30.
// Floating point is used only to guide bisections or obtain checked sqrt trials.
#include <cmath>
#include <algorithm>
#include <array>
#include <cassert>
#include <iostream>
#include <fstream>
#include <cstdint>
#include <vector>
#include <string>
#include <map>
#include <ctime>
#include <chrono>
#include <sstream>
#include <stdexcept>
using namespace std;
using I=int64_t;
using W=__int128_t;
const I U=I(1)<<30;
const I INF=1000000*U;
const I D=I(1)<<14;
const I DX=U/D;
const I NN=9*D;
static uint32_t tab[NN+1][2];
void need(bool x){if(!x)throw runtime_error("arithmetic check failed");}
inline I narrow(W v){need(v>-(W(1)<<62) && v<(W(1)<<62));return I(v);}
inline I down(I a,I b){return narrow((W(a)*b)>>30);}
inline I up(I a,I b){return narrow((W(a)*b+U-1)>>30);}
inline I divlo(I a,I b){ // nonnegative; clipping allowed for lower bounds
    need(a>=0&&b>0);
    if(a<=8*U-1)return min(INF,(a*U)/b);
    return I(min<W>(INF,(W(a)*U)/b));
}
inline I divhi(I a,I b){
    need(a>=0&&b>0);
    if(a<=7*U&&b<=U)return (a*U+b-1)/b;
    W t=(W(a)*U+b-1)/b;
    need(t < (W(1)<<62));
    return I(t);
}
inline I root(I a){
    need(a>=0&&a<=2*U);
    I x=I(sqrt(double(a*U)));
    while(x*x>a*U)--x;
    while((x+1)*(x+1)<=a*U)++x;
    return x;
}
struct R {
  I l,h;
  R():l(0),h(0){}
  R(I a):l(a),h(a){}
  R(I a,I b):l(a),h(b){need(a<=b);}
  I loabs() const {return max<I>(0,max(l,-h));}
  I hiabs() const {return max(h,-l);}
  R cap(I a,I b)const{return R(max(a,l),min(b,h));}
};
inline R operator+(R a,R b){return R(a.l+b.l,a.h+b.h);}
inline R operator-(R a){return R(-a.h,-a.l);}
inline R operator-(R a,R b){return a+-b;}
inline R operator*(R a,R b){
    if(a.l>=0&&b.l>=0)return {down(a.l,b.l),up(a.h,b.h)};
    I x=down(a.l,b.l),y=down(a.l,b.h),z=down(a.h,b.l),t=down(a.h,b.h);
    return {min({x,y,z,t}),max({x,y,z,t})+1};
}
inline R operator/(R a,R b){
    need(b.l>0);
    return {(a.l>=0? divlo(a.l,b.h):-divhi(-a.l,b.l)),
            (a.h>=0? divhi(a.h,b.l):-divlo(-a.h,b.h))};
}
inline R nn(R a){return {max<I>(0,a.l),max<I>(0,a.h)};}
inline R sqr(R a){return {down(a.loabs(),a.loabs()),up(a.hiabs(),a.hiabs())};}
inline R sqrtR(R x){return {root(max<I>(x.l,0)),root(max<I>(x.h,0))+1};}
inline R absR(R x){return {x.loabs(),x.hiabs()};}
inline R fracbox(I a,I b){return R(a*U/b,(a*U+b-1)/b);}
// Linear interpolation. 1/8 mesh^2 sup|f''| < 1/2 arithmetic unit.
inline I lut(I x,int j){
    if(x>=9*U)return 0;
    I i=x/DX;I k=x-i*DX;
    return (I(tab[i][j])*(DX-k)+I(tab[i+1][j])*k)/DX;
}
inline I qlo(I x){return x<0? U-min(U,lut(-x,0)+3):max<I>(0,lut(x,0)-1);}
inline I qhi(I x){return x<0? U-max<I>(0,lut(-x,0)-1):min(U,lut(x,0)+3);}
inline I plo(I x){return max<I>(0,lut(abs(x),1)-1);}
inline I phi(I x){return lut(abs(x),1)+3;}
inline R Q(R x){return {qlo(x.h),qhi(x.l)};}
inline R density(R x){return {plo(x.hiabs()),phi(x.loabs())};}
inline R invQ(R p){
    need(p.l>qhi(5*U)&&p.h<qlo(0));
    I l=0,h=5*U;
    while(h-l>1){I m=(l+h)/2;if(qlo(m)>p.h)l=m;else h=m;}
    I lo=l;l=0;h=5*U;
    while(h-l>1){I m=(l+h)/2;if(qhi(m)<p.l)h=m;else l=m;}
    return {lo,h};
}
inline R Bcut(I t){return invQ(Q(R(t))*fracbox(2,3));}
inline R Acut(I t){return invQ(Q(R(t))*fracbox(1,3));}
struct Cuts{
    R z,B,A;
    I H,G;
    Cuts(R t):z(t){
        R bl=Bcut(t.l),bh=Bcut(t.h),al=Acut(t.l),ah=Acut(t.h);
        B=R(bl.l,bh.h);A=R(al.l,ah.h);
        R lb=density(bl)/Q(bl);
        H=(density(al)/Q(al)-lb).h;
        G=(lb-density(R(t.l))/Q(R(t.l))).h;
    }
};
inline I pplus(I x,I d){return d<=0?0:qlo(divhi(x,d));}
inline I pmax(I x,I d){return d<=0?U/2:qhi(divlo(x,d));}
// P{|N(mu,sig^2)|<=width}. All limits in the checker apply to positive definite inputs.
inline R inside(R width,R center,R sig){
    I l=center.loabs(),h=center.hiabs();
    I a=(h>=width.l? pplus(h-width.l,sig.l) : U-pmax(width.l-h,sig.h));
    I b=(l>width.h? pmax(l-width.h,sig.h) : U-pplus(width.h-l,sig.l));
    I lo=max<I>(0,a-pmax(h+width.l,sig.h));
    I hi=min<I>(U,b-pplus(l+width.h,sig.l));
    if(sig.l>0){
        I m=divlo(max<I>(0,l-width.h),sig.h);
        hi=min(hi,divhi(up(2*width.h,phi(m)),sig.l));
    }
    return R(lo,hi);
}
inline R tent(R ratio,int id){
    auto c=[&](I v){return min(U-v,id==0? v:(id==1?v/2:2*v));};
    I cut=id==0?U/2:(id==1?2*U/3:U/3);
    I l=max<I>(0,min(c(ratio.l),c(ratio.h)));
    I h=(ratio.l<=cut+1&&ratio.h>=cut-1)?(id==0?U/2:(id==1?U/3+1:2*U/3+1)):max(c(ratio.l),c(ratio.h))+1;
    return {l,min<I>(U,max<I>(0,h))};
}
inline R tailratio(R y,R delta){
    I lo=divlo(qlo(y.h+delta.h),qhi(y.h));
    I hi=divhi(qhi(y.l+delta.l),qlo(y.l));
    return {min(U,lo),min(U,hi)};
}

struct Edge {
    R r,s,b,c,k,j,sd,ctr,ctrn,rr;
    int sign; // sign of k*j, 0 if unknown
    bool possible=true;
    Edge(R rin,R bin,R cin):r(rin),b(bin),c(cin){
        s=sqrtR(R(U)-sqr(r));
        k=(b-r*c)/s;
        j=(c-r*b)/s;
        if(k.loabs()>U||j.loabs()>U){possible=false;return;}
        k=k.cap(-U,U);j=j.cap(-U,U);
        R x=R(U)-sqr(c)-sqr(k),y=R(U)-sqr(b)-sqr(j);
        I minD=max<I>(0,max(x.l,y.l)),maxD=min(x.h,y.h);
        if(maxD<=0||minD>maxD){possible=false;return;}
        sd=sqrtR(R(minD,maxD));
        ctr=(b+c)/(R(U)+r);
        ctrn=(b-c)/(R(U)-r);
        if(ctr.loabs()>U*2||ctrn.loabs()>U*200){possible=false;return;}
        ctrn=ctrn.cap(-200*U,200*U);
        rr=R(U)+r;
        R vv=k*j;
        sign=vv.l>=0?1:(vv.h<=0?-1:0);
        if((k.l==0&&k.h==0)||(j.l==0&&j.h==0))sign=2;
    }
};
struct Box{R a,b,c,z;int sign;};



inline I diffcost(R F1,R F2,int s,I cap,I pp,I pm,I wl,I wh,I &gain){
    // coefficient of F1-F2; s=+1 when the difference is nonnegative
    if(s>=0){
        I d=max<I>(0,F1.l-F2.h);
        gain+=down(wl,down(pm,d));
    }
    if(s==1||s==2)return 0;
    return up(wh,up(pp,min(cap,max<I>(0,F2.h-F1.l))));
}

static I order_loss(const Edge&e,R y,I width,I xv,I aa){
    // |F1-F2| <= min(1, |k*j| xy / (s^2 sig^2) min(1,1.65 width/sig)).
    if(e.sd.l<=0)return U;
    I n=up(aa,up(xv,y.h));
    if(width*165<100*e.sd.l)n=up(n,divhi(165*width,100*e.sd.l));
    I den=down(down(e.s.l,e.s.l),down(e.sd.l,e.sd.l));
    if(den<=0 || n>=den)return U;
    return divhi(n,den);
}
static I directed(const Edge&e,const Cuts&cc,int grid){
    if(e.r.h==0)return 0;
    I first=0,second=0,neg=0;
    I aa=up(e.k.hiabs(),e.j.hiabs());
    for(int side=0;side<2;++side){
        R y=side?cc.z:cc.B;
        R y0=y*e.s/e.rr;
        R y1=y*e.rr/e.s;
        R m0=e.ctr*y,m1=e.ctrn*y;
        for(int u=0;u<7*grid;++u){
            R v=R(I(u)*U/grid, (I(u+1)*U+grid-1)/grid);
            R dx=e.s*v;
            R t=tailratio(y,dx);
            R h=tent(t,0),g(0),w(0);
            if(side){
                h=tent((t*fracbox(3,2)).cap(0,2*U),0);
                g=tent(t,1);w=tent(t,2);
            }
            R p=e.r*v;
            I pm=plo(y1.h+p.h),pp=phi(y1.l+p.l);
            I dp=max<I>(0,plo((y0-p).hiabs())-pp);
            R a=m0+e.k*v, b=m1+e.k*v;
            R A=inside(cc.z,a,e.sd);
            R B=inside(cc.z,b,e.sd);
            I cap1=order_loss(e,y,cc.z.h,y.h+dx.h,aa);
            int sign=e.sign;
            I gain=0;
            if(side==0){
                first+=down(down(h.l,dp),A.l);
                neg+=diffcost(A,B,sign==2?2:-sign,cap1,pp,pm,h.l,h.h,gain);
            }else{
                R C=inside(cc.B,a,e.sd),D=inside(cc.B,b,e.sd);
                I cap2=order_loss(e,y,cc.B.h,y.h+dx.h,aa);
                first+=down(dp,down(g.l,U-A.h)+down(h.l,max<I>(0,C.l-A.h)));
                neg+=diffcost(B,A,sign,cap1,pp,pm,w.l,w.h,gain);
                neg+=diffcost(C,D,sign==2?2:-sign,cap2,pp,pm,h.l,h.h,gain);
            }
            second+=gain;
        }
    }
    // pointwise bound 4*r*Q(7) for the integrated adverse remainder
    I value=down(e.r.l,(first+second)/grid)-up(e.r.h,(neg+grid-1)/grid)-up(e.r.h,4*qhi(7*U));
    return value;
}
inline bool prune(Box& p){
    R &a=p.a,&b=p.b,&c=p.c;
    a.l=max({a.l,b.l,c.l});b.l=max(b.l,c.l);
    b.h=min(b.h,a.h);c.h=min(c.h,b.h);
    if(a.l>a.h||b.l>b.h||c.l>c.h)return true;
    I product=down(a.l,b.l);
    I ss=up(root(U-down(a.l,a.l))+1,root(U-down(b.l,b.l))+1);
    if(p.sign==1){
        if(c.l>=up(a.h,b.h))return true;
        c.h=min(c.h,up(a.h,b.h));
        c.l=max(c.l,product-ss);
    }else c.h=min(c.h,ss-product);
    if(c.l>c.h)return true;
    return false;
}

#include "tri_rect.hpp"
#include "tri_dup.hpp"
static bool quickcheck=1;
static bool quick(const vector<Edge>& edges,const Cuts& cc){
    // Symmetric positive terms only. Negative terms bounded by their full integrated weights.
    I acc=0;
    for(const Edge&e:edges){
        R ell=e.rr/e.s;
        I pz=phi(down(ell.l,cc.z.l));
        I pb=phi(down(ell.l,cc.B.l));
        I neg0=up(pz,cc.H+cc.G);
        I neg1=up(pz+pb,cc.H);
        I sden=down(down(e.s.l,e.s.l),down(e.sd.l,e.sd.l));
        I num=up(e.k.hiabs(),e.j.hiabs());
        if(sden>0&&num<16*sden){
            I coef=divhi(num,sden);
            I v1=up(up(coef,cc.z.h),11*U/10+1);
            I v2=up(up(coef,cc.B.h),7*U/10+1);
            I v3=up(up(coef,cc.z.h),7*U/10+1);
            neg0=min(neg0,up(pz,v1));
            neg1=min(neg1,up(pb,v2)+up(pz,v3));
        }
        I loss=e.sign==1?neg1:(e.sign==-1?neg0:max(neg0,neg1));
        acc-=up(divhi(e.r.h,e.s.l),loss);
        if(e.r.l==0)continue;
        for(int y=0;y<2;y++){
            R B=y?cc.z:cc.B;
            R m=e.ctr*B, v0=B*e.s/e.rr, v1=B*e.rr/e.s;
            const int n=5;
            for(int i=0;i<2*n;++i){
                R v((i*U)/n,((i+1)*U+n-1)/n);
                R tb=tailratio(B,e.s*v);
                I weight=tent(tb,y).l;
                I density_gain=max<I>(0,plo((v0-e.r*v).hiabs())-phi((v1+e.r*v).l));
                R cp=inside(cc.z,m+e.k*v,e.sd);
                acc+=down(e.r.l,down(weight,down(density_gain,y?U-cp.h:cp.l)))/n;
            }
        }
    }
    return acc>0;
}
static int test(const Box&p,int grid,int dep){
    R a=p.a,b=p.b,c=(p.sign>0?p.c:-p.c);
    vector<Edge> edges;edges.reserve(6);
    edges.emplace_back(a,b,c);edges.emplace_back(a,c,b);
    edges.emplace_back(b,a,c);edges.emplace_back(b,c,a);
    edges.emplace_back(p.c,a,p.sign>0?b:-b);
    edges.emplace_back(p.c,b,p.sign>0?a:-a);
    for(const Edge&e:edges)if(!e.possible)return 1;
    Cuts cc(p.z);
    if(p.z.l==0)return central(p,cc,10,false)?6:0;
    if(dupcheck(p,cc))return 5;
    if(p.z.l< U/2 && central(p,cc,6,false))return 6;
    if(quickcheck&&quick(edges,cc))return 2;
    if(p.z.l< U && central(p,cc,dep<12?2:6,true))return 7;
    int n=grid;
    if(dep<8)n=min(3,n);
    I score=0;
    for(const auto&e:edges)score+=directed(e,cc,n);
    if(score>0)return 3;
    if(p.z.l< U && dep>=23 && central(p,cc,16,true))return 7;
    if((dep>=17&&score>-U/80)||(dep>=35&&score>-U/8)){
        int high=max(n*2,min(180,int(3.0*U/p.z.l)));
        I sc=0;
        for(const auto&e:edges)sc+=directed(e,cc,high);
        if(sc>0)return 4;
    }
    return 0;
}
static int splitid(const Box&p){
    if(p.z.l==0) return 3;  // no division by zero, shrink towards the q=1 face first
    double a=double(p.a.h)/U,b=double(p.b.h)/U,c=double(p.c.h)/U;
    array<double,4> sz={double(p.a.h-p.a.l)/min(.4,2*(1-a)),
                        double(p.b.h-p.b.l)/min(.4,2*(1-b)),
                        double(p.c.h-p.c.l)/min(.4,2*(1-c)),
                        double(p.z.h-p.z.l)/min(.5,double(p.z.l)/U)};
    return max_element(sz.begin(),sz.end())-sz.begin();
}
static void pr(ostream&out,const Box&p){
    out<<p.sign;
    for(const auto&v:{p.a,p.b,p.c,p.z})out<<" "<<v.l<<" "<<v.h;
}
static long long total[9];
static int maxdepth=0;
static long long LIMIT=50000;
static int maxd=44;
static auto start=chrono::steady_clock::now();
double seconds(){return chrono::duration<double>(chrono::steady_clock::now()-start).count();}
static int process(Box p,int dep,int grid){
    if(prune(p)){++total[1];return 1;}
    maxdepth=max(maxdepth,dep);
    int t=test(p,grid,dep);
    if(t){++total[t];return t;}
    if(dep==maxd){
        if(++total[8]<=3){cout<<"open ";pr(cout,p);cout<<endl;}
        return (total[8]>5?-1:0);
    }
    if(total[0]>=LIMIT){cout<<"budget ";pr(cout,p);cout<<endl;return -1;}
    ++total[0];
    if(total[0]%25000==0){cerr<<"fine "<<total[0]<<" "<<seconds()<<" ";pr(cerr,p);cerr<<endl;}
    int id=splitid(p);
    Box q=p;
    R *l[]={&p.a,&p.b,&p.c,&p.z},*r[]={&q.a,&q.b,&q.c,&q.z};
    I h=(l[id]->l+l[id]->h)/2;
    if(h==l[id]->l){cout<<"grid ";pr(cout,p);cout<<endl;return -1;}
    l[id]->h=h;r[id]->l=h;
    need(l[id]->l<l[id]->h && r[id]->l<r[id]->h && l[id]->h==r[id]->l);
    int t1=process(p,dep+1,grid);
    if(t1<0)return -1;
    int t2=process(q,dep+1,grid);
    return t2<0?-1:(t1&&t2?1:0);
}
int main(int argc,char**argv){
    ifstream in("tmp/normal.bin",ios::binary);
    in.read((char*)tab,sizeof(tab));
    need(in.gcount()==sizeof(tab) &&tab[0][0]==U/2);
    if(argc<5){cerr<<"args: z0 z1 in thousandths; sign; grid; optional depth, limit, minR, maxR (millionths)"<<endl;return 2;}
    initow();
    int z0=stoi(argv[1]),z1=stoi(argv[2]),sign=stoi(argv[3]),gr=stoi(argv[4]);
    if(argc>5)maxd=stoi(argv[5]);
    if(argc>6)LIMIT=stoll(argv[6]);
    int amin=argc>7?stoi(argv[7]):70000;
    int amax=argc>8?stoi(argv[8]):999550;
    need(z0>=0 && z1>z0 && z1<=4600 && amin>0&&amin<amax&&amax<999900);
    need(sign==1||sign==-1);need(gr>0&&gr<=150);
    I hi=(I(amax)*U+999999)/1000000;
    Box b{{I(amin)*U/1000000,hi},{0,hi},{0,hi},{I(z0)*U/1000,(I(z1)*U+999)/1000},sign};
    cout<<"start ";pr(cout,b);cout<<" g "<<gr<<" depth "<<maxd<<" limit "<<LIMIT<<endl;
    int status=process(b,0,gr);
    bool ok=status>0&&!total[8];
    cout<<(ok?"closed":"unresolved")<<" ";for(auto x:total)cout<<x<<" ";
    cout<<"depth "<<maxdepth<<" seconds "<<seconds()<<endl;
    return ok?0:3;
}
\end{lstlisting}
\subsection{tri\_rect.hpp}
\begin{lstlisting}
// Rigorous enclosure of Owen's T integral on a uniform grid. Uses only integer arithmetic.
const int HH=256,AA=512;
const I DH=U/HH, DA=U/AA;
static I ow[8*HH+1][AA+1];
static void initow(){
    for(int i=0;i<=8*HH;++i){
        I h=i*DH,ph=plo(h);
        I sum=0,old=0;
        for(int j=0;j<=AA;++j){
            I x=j*DA;
            I f=divlo(down(ph,plo(down(h,x))),U+up(x,x));
            if(j)sum+=f+old;
            ow[i][j]=sum/(2*AA);
            old=f;
        }
    }
}
// all errors below include interpolation and grid-generation errors
static R Tsmall(I h,I a){
    need(h>=0&&a>=0&&a<=U);
    if(h>=8*U)return R(0,3);
    if(a==0)return R(0);
    int j=min(I(AA-1),a/DA),i=h/DH;
    I v=a-j*DA,u=h-i*DH;
    I c0=ow[i][j]+down(ow[i][j+1]-ow[i][j],v*AA);
    I c1=ow[i+1][j]+down(ow[i+1][j+1]-ow[i+1][j],v*AA);
    I est=c0+down(c1-c0,u*HH);
    return R(max<I>(0,est-2450),est+2450);
}
// T(h,a) for a positive ratio. The arguments h and a are exact lattice points.
static R Tpos(I h,I a){
    need(h>=0&&a>=0);
    if(a<=U)return Tsmall(h,a);
    R r=Q(R(h)),u=Q(R(down(h,a),up(h,a)));
    R base=(r+u)*R(U/2)-r*u;
    I b=down(h,a),c=up(h,a);
    return base-R(Tsmall(c,divlo(U,a)).l,Tsmall(b,divhi(U,a)).h);
}
static R Tsign(I h,I x){
    if(x>=0)return Tpos(h,x);
    return -Tpos(h,-x);
}
static R Th(I h,I k,I rho,R sig){
    R ans=R(k)-R(rho)*R(h);
    R q=R(h)*sig;
    if(q.l<=0)return R(-U/4,U/4);
    R a=ans/q;
    // For saturated lower divisions, T is monotone. The other endpoint has no saturation.
    return R(Tsign(h,a.l).l,Tsign(h,a.h).h);
}
static R Jpoint(I h,I k,I rho){
    need(h>=0&&k>=0&&rho>=-U&&rho<=U);
    if(max(h,k)>=8*U)return R(0,3);
    if(rho==U)return Q(R(max(h,k)));
    if(rho==-U)return R(0);
    if(h==0||k==0){
        if(k==0)swap(h,k);
        R sig=sqrtR(R(U)-sqr(R(rho)));
        if(sig.l<=0)return R(0,qhi(k));
        R ratio0=R(rho)/sig;
        return Q(R(k))*R(U/2)+R(Tsign(k,ratio0.l).l,Tsign(k,ratio0.h).h);
    }
    R sig=sqrtR(R(U)-sqr(R(rho)));
    R z=(Q(R(h))+Q(R(k)))*R(U/2)-Th(h,k,rho,sig)-Th(k,h,rho,sig);
    return z.cap(0,qhi(max(h,k)));
}
struct CThresholds {
    // A, B are the higher and lower cut, oriented on the two sides.
    I A[2],B[2];
};
static CThresholds corners(R r,R xr,const Cuts&c){
    // Minimum standardized residual cuts in each sign. All exact cuts are positive.
    R sig=sqrtR(R(U)-sqr(r));
    R shift=r*xr;
    CThresholds x{};
    for(int j=0;j<2;++j){
        R off=j?-shift:shift;
        x.A[j]=max<I>(0,(R(c.A.l)-off).l>0?divlo((R(c.A.l)-off).l,sig.h):0);
        x.B[j]=max<I>(0,(R(c.B.l)-off).l>0?divlo((R(c.B.l)-off).l,sig.h):0);
    }
    return x;
}
static I condition_pair(R a,R b,R gamma,R xx,const Cuts&c){
    auto X=corners(a,xx,c),Y=corners(b,xx,c);
    I cost=U;
    for (int i=0;i<2;++i)cost-=qhi(X.A[i])+qhi(Y.A[i]);
    for(int i=0;i<2;++i)for(int j=0;j<2;++j){
        R t=i==j?gamma:-gamma;
        cost+=Jpoint(X.A[i],Y.B[j],t.l).l+Jpoint(X.B[i],Y.A[j],t.l).l
            -Jpoint(X.B[i],Y.B[j],t.h).h;
    }
    return max<I>(0,cost);
}
// An elementary lower bound from two-sided bivariate threshold control.
static I centered_gain(R a,R b,R x,const Cuts&c){
    I val=U;
    for(R r:{a,b}){
        R ss=sqrtR(R(U)-sqr(r));
        R m=absR(r)*x;
        I B0=divlo(max<I>(0,c.B.l-m.h),ss.h);
        I A0=divlo(max<I>(0,c.A.l-m.h),ss.h);
        val-=max(2*qhi(A0),qhi(B0));
    }
    return max<I>(0,val);
}
static bool central(const Box& p,const Cuts& c,int bins,bool useOwen){
    R a=p.a,b=p.b,d=p.sign>0?p.c:-p.c;
    R z=p.z;
    R h=R(U)-Q(z)*R(2*U);
    R R0[]={a,b,d};
    R S0[]={sqrtR(R(U)-sqr(a)),sqrtR(R(U)-sqr(b)),sqrtR(R(U)-sqr(d))};
    I expense=0;
    R gm[3];
    for(int j=0;j<3;++j){
        int k=(j+1)%3,l=(j+2)%3;
        R den=S0[j]*S0[k];
        if(den.l<=0)return false;
        R w=(R0[l]-R0[j]*R0[k])/den;
        if(w.loabs()>=U)return true;
        gm[j]=w.cap(-U,U);
    }
    for(int j=0;j<3;++j){
        // pair j, conditional sd of the other variable is at least
        // residual sd after one projection, times sqrt(1-partial^2).
        int k=(j+1)%3,l=(j+2)%3;
        I sd=max(down(S0[k].l,root(U-up(gm[j].hiabs(),gm[j].hiabs()))),
                 down(S0[l].l,root(U-up(gm[l].hiabs(),gm[l].hiabs()))));
        I overlap=U-2*pplus(z.h,S0[j].l);
        I tr=sd>0?U-2*pplus(c.A.h,sd):U;
        expense+=up(overlap,tr);
    }
    I sum=0;I triple=0;
    // Average over the central coordinate. Uniform on [0,z] lower bounds a
    // decreasing bound. The Owen rectangle bound is not monotone, so use
    // actual masses of the subintervals in that case.
    for(int i=0;i<bins;++i){
        R xl=z*fracbox(i,bins),xr=z*fracbox(i+1,bins);
        R xx(max<I>(0,xl.l),xr.h);
        I w=(U/bins);
        if(useOwen){
            // bin in |X| conditional quantiles, common weight exactly 1/bins
            if(i>0)xx.l=max<I>(0,invQ(R(U/2)-h*fracbox(i,2*bins)).l);
            if(i+1<bins)xx.h=invQ(R(U/2)-h*fracbox(i+1,2*bins)).h;
        }
        if(useOwen) {
            // Lower bound on the triple overlap, conditional on coordinate one.
            I tx[2],ty[2],ell=U;
            R r=R0[0],s=R0[1];
            for(int q=0;q<2;q++){
                R xoff=q?-(r*xx):r*xx, yoff=q?-(s*xx):s*xx;
                tx[q]=divlo(max<I>(0,z.l-xoff.h),S0[0].h);
                ty[q]=divlo(max<I>(0,z.l-yoff.h),S0[1].h);
                ell-=qhi(tx[q])+qhi(ty[q]);
            }
            for(int q=0;q<2;q++)for(int e=0;e<2;e++)
                ell+=Jpoint(tx[q],ty[e],q==e?gm[0].l:-gm[0].h).l;
            triple+=down(w,max<I>(0,ell));
        }
        for(int j=0;j<3;++j){
            R r=R0[j],s=R0[(j+1)%3];
            I val=centered_gain(r,s,xx,c);
            if(useOwen)val=max(val,condition_pair(r,s,gm[j],xx,c));
            sum+=down(w,val);
        }
    }
    return sum-expense+max(triple,down(max<I>(0,h.l),max<I>(0,h.l)))>U;
}
\end{lstlisting}
\subsection{tri\_dup.hpp}
\begin{lstlisting}
// Compare disjoint gains and losses with averaging the two possible duplicates.
static I pairdef(R r,const Cuts &c,int n){
    if(r.l==0)return 0;
    R s=sqrtR(R(U)-sqr(r)),h=c.z*s/(R(U)+r),j=c.z*(R(U)+r)/s;
    I g=0;
    for(int i=0;i<3*n;++i){
        R v((i*U)/n,((i+1)*U+n-1)/n);
        R val=tailratio(c.z,s*v);
        I f=tent(val,2).l+2*tent(val,1).l;
        R shift=v*r;
        I d=max<I>(0,plo((h-shift).hiabs())-phi((j+shift).l));
        g+=down(f,d);
    }
    return down(down(2*qlo(c.z.h),r.l),g/(3*n));
}
static bool dupcheck(const Box&p,const Cuts&c){
    if(p.a.l<4*U/5)return false;
    R a=p.a,b=p.b,d=p.sign>0?p.c:-p.c;
    R v=sqrtR(R(U)-sqr(a));
    I gap=down(a.l,c.A.l)-c.B.h;
    if(gap<=0)return false;
    I h=divlo(gap,v.h);
    I a1=up(2*qhi(c.A.l),qhi(h));
    I a2=up(up(2*phi(c.A.l),divhi(v.h,a.l)),max<I>(0,phi(h)-down(h,qlo(h))));
    // If the third absolute value lies between B and A, a reference
    // rejection complement can also be lost on U<z, V>=B. Charge the
    // full probability of this second type, even without the third cut.
    I loss=min(a1,a2);
    I h2=divlo(max<I>(0,c.B.l-up(a.h,c.z.h)),v.h);
    I more=up(U-2*qlo(c.z.h),2*qhi(h2));
    I gap2=down(a.l,c.B.l)-c.z.h;
    if(gap2>0){
        I h3=divlo(gap2,v.h);
        more=min(more,up(2*qhi(c.B.l),qhi(h3)));
        more=min(more,up(up(2*phi(c.B.l),divhi(v.h,a.l)),max<I>(0,phi(h3)-down(h3,qlo(h3)))));
    }
    loss+=more;
    I gain=pairdef(b,c,8);
    if(gain>loss)return true; // compare only against the first duplicate
    gain=(gain+pairdef(absR(d),c,8))/2;
    R sm=sqrtR((R(U)-a)*R(U/2));
    R co=sqrtR((R(U)+a)*R(U/2));
    R alpha=(b+d)/(co+co), beta=(b-d)/(sm+sm);
    if(alpha.loabs()>U||beta.loabs()>U)return true;
    // Only canonical feasible orderings have to be retained.
    if(alpha.h<0||beta.h<0)return true;
    alpha=alpha.cap(0,U);beta=beta.cap(0,U);
    R res=R(U)-sqr(alpha)-sqr(beta);
    if(res.h<=0)return true;
    R sig=sqrtR(nn(res));
    for(int i=0;i<16;i++){
        R f((i+1)*U/8,(i+2)*U/8);
        R df=sm*f;
        for(int t=0;t<2;t++){
            R mark=(t==0? c.B:c.z);
            I roof=(t==0? c.A.l:c.B.l);
            for(int m=0;m<4;m++){
                R w(m*U/2-U,(m+1)*U/2-U); // actual coordinates mark+df*(w +- 1)
                R loc=mark+df*w;
                if((mark+df*(w+R(U))).h>=roof)continue;
                if((df*(R(U)-w)).h>=2*mark.l)continue;
                R T=loc/co;
                I factor=down(down(plo(T.hiabs()),plo(f.h)),df.l)/16;
                for(int q:{-1,1}){
                    R mu=T*alpha+(q==1?f*beta:-(f*beta));
                    R center=inside(c.z,mu,sig);
                    I good=t==0?center.l:max<I>(0,inside(c.A,mu,sig).l-center.h);
                    gain+=down(factor,good);
                    if(gain>loss)return true;
                }
            }
        }
    }
    return false;
}
\end{lstlisting}

\end{document}